\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=21mm,bottom=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{143C69}
\usepackage[colorlinks=true,allcolors=black,urlcolor=ink,
  pdfauthor={Samuil Petkov},
  pdftitle={Where and When Does a Typical Toppling Occur?}]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\brsource}{https://github.com/nitromannitol/Sandpile-Percolation-Ball/blob/bdd562e88db5bf18f57a774aa02834962936cec7/paper/sections}
\newtheorem*{corollary}{Corollary}
\newtheorem*{moments}{Moment theorem}
\newtheorem*{sources}{Moving sources}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\begin{center}
{\Large\bfseries Where and When Does a Typical Toppling Occur?\par}
\vspace{9pt}
{\large Samuil Petkov\par}
{\small Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris\par}
{\small 15 December 2026\par}
\end{center}

\begin{abstract}
Add $n$ grains one by one at a fixed site on the infinite cluster of supercritical bond percolation on $\Z^d$, with opening probability below one.
Start from an empty pile and let it settle after each addition.
Choose a toppling uniformly from the whole record, counting repeated topplings at a site separately.
In the plane, the probability that the chosen toppling occurred in the second half of the additions tends to three quarters.
Measure its distance from the source in units of the limiting radius at that addition.
The squared relative distance converges in law to the product of two independent uniform variables on $[0,1]$.
In the limit it is independent of the fraction of grains already added.
We derive the joint law in every dimension $d\ge2$ from Bou-Rabee's ball theorem.

To study the earliest additions, give every toppling at addition $m$ the critical weight $(n/m)^{1+2/d}$.
For a fixed source, the resulting law of $\log m/\log n$ tends to the uniform law on $[0,1]$.
Choosing the source after observing the bonds can change this limit.
Without assuming a shape theorem, we show that the largest mean critical weight over sources within distance $Cn^{1/d}$ of the origin has order $(\log n)^{(2d-3)/(d-1)}$.
In the plane we can choose two sources on a path attached to the cluster at one end.
We place one source at the tip and the other at the midpoint.
Even after we normalize the weights separately, the two probabilities of selecting a toppling in the first $\lfloor\sqrt n\rfloor$ additions stay a positive distance apart.
In higher dimensions a path leading to a chamber yields the maximal order.
\end{abstract}

\section{Sampling from the List of Topplings}

Open each nearest-neighbour bond of $\Z^d$ independently with probability $p$, where $d\ge2$ and $p_c(d)<p<1$. Here $p_c(d)$ is the percolation threshold. An infinite open cluster exists almost surely. Its uniqueness follows from the Burton--Keane theorem~\cite[Theorem~2]{BK}. Denote it by $V$. Fix a source $o\in V$. Starting from an empty pile, add one grain at $o$ and let the pile settle before adding the next. A site with at least as many grains as open neighbours can topple, sending one grain to each of them. The topplings triggered by one addition form its avalanche.

Record a pair $(m,x)$ each time $x$ topples during addition $m$, keeping all repetitions. The \emph{odometer} $u_m(x)$ counts the topplings at $x$ through addition $m$. With $u_0=0$, the length of the record so far is $L_m=\sum_{x\in V}u_m(x)$. After $n$ additions, pick one of the $L_n$ entries uniformly. Conditional on the open bonds, the addition number $M$ and the site $X$ of this entry have law
\begin{equation}\label{sampling}
 \Prob_o(M=m,X=x)=\frac{u_m(x)-u_{m-1}(x)}{L_n},
 \qquad 1\le m\le n,\quad L_n>0 .
\end{equation}
An avalanche of size $k$ contributes $k$ entries, so its chance of being selected is $k/L_n$. Sampling an addition uniformly would give each avalanche probability $1/n$, even one with no topplings. Bhupatiraju, Hanson and J\'arai~\cite{BHJ} study the avalanche produced by adding one grain to a stationary sandpile. Here each grain lands on the pile left by all preceding additions.

A different size bias arises when one stops adding grains as soon as the pile can no longer stabilize. On a finite Eulerian graph, Levine~\cite[Corollary~7]{Levine} allows negative initial heights and counts the grains lost to a sink in the associated avalanche, the \emph{burst size}. As the sum of the initial heights tends to $-\infty$, the probability of a burst of size $k$ at this threshold tends to $k$ times its stationary probability. In~\eqref{sampling} we weight an avalanche by the number of topplings it contains.

To locate a toppling we need a length scale. In Bou-Rabee's ball theorem~\cite{BR}, let $\rho$ denote the limiting grain density per unit of ambient volume. Write $\omega_d$ for the volume of the Euclidean unit ball and $b=(\rho\omega_d)^{-1/d}$. The limiting ball at addition $m$ has radius $b m^{1/d}$ in lattice units. To count topplings we use a walk that crosses each open edge at rate one. Its total jump rate at a site is the number of open neighbours. With this choice of clock the diffusively rescaled walk has limiting generator $\kappa\Delta$~\cite[Theorem~1.1(a)]{ABDH}.

On the full lattice, Levine and Peres~\cite[Theorem~1.4]{LP} bound the set of sites ever visited between two balls of radii of order $n^{1/d}$. Pegden and Smart~\cite[Theorem~1.1]{PS} proved weak convergence of the rescaled heights. Even with all bonds present, one can introduce disorder through the initial heights. For a bounded stationary ergodic background with heights at most $2d-2$, Bou-Rabee~\cite[Theorem~9.2]{BRrand} obtains local uniform convergence of the rescaled single-source odometer away from the source. In the present problem all initial heights vanish. The disorder enters through the open bonds, which determine the Laplacian. The radial law below uses the odometer profile in~\cite{BR}. We make no prediction at $p=1$.

\begin{corollary}
Under the ball theorem of~\cite{BR}, almost surely, for every fixed $C>0$, uniformly in $o\in V$ with $|o|\le Cn^{1/d}$,
\begin{equation}\label{limit}
 \frac{L_n}{n^{1+2/d}}\longrightarrow
 c:=\frac{b^2}{2(d+2)\kappa},\qquad
 \left(\frac Mn,\frac{X-o}{bM^{1/d}}\right)
 \Longrightarrow \left(U_0^{d/(d+2)},\,U_1^{1/2}U_2^{1/d}D\right).
\end{equation}
Here $U_0,U_1,U_2$ are independent uniforms on $[0,1]$, and $D$ is an independent uniform direction on the unit sphere. The second convergence is weak under~\eqref{sampling}.
\end{corollary}

Measuring distance at the time of the toppling is essential for the independence in~\eqref{limit}. In units of the final radius $bn^{1/d}$ the position would carry an extra factor $(M/n)^{1/d}$ and retain a dependence on the addition time. Even with the current radius, the first few additions require care. Section~\ref{moments} gives the threshold for weighting a toppling by an inverse power of its addition time. Sections~\ref{moving} and~\ref{maxupper} determine how large the moment at that threshold can be when we choose the source after observing the bonds.

\section{Counting All Topplings}\label{total}

The limiting odometer is singular at the source. Convergence away from the source leaves open the possibility that a positive fraction of all topplings occur in a shrinking neighbourhood of that point. We first compute the total $L_n$ directly from the final grain distribution using Bou-Rabee's torsion estimate. At the end of Section~\ref{profile} we give a second proof using only the weak convergence of the grain measure from the ball theorem.

Write $x\sim y$ for an open bond and $\Delta_V f(x)=\sum_{y\sim x}(f(y)-f(x))$. Each toppling changes its site's height by minus its open degree and increases each neighbouring height by one. The final heights $\eta_n$ therefore satisfy
\begin{equation}\label{heights}
 \eta_n=n\delta_o+\Delta_V u_n,\qquad
 \sum_{x\in V}\eta_n(x)=n,
\end{equation}
where $\delta_o$ denotes a unit mass at $o$.

We will need a finite bound on the number of distinct sites that topple. Start with $m$ grains at $o$. In any finite legal sequence, order the toppled sites by the times of their last topplings. Each open edge between two of these sites delivers a grain from its later endpoint to its earlier one at the later endpoint's last toppling. All these grains remain, so there are at most $m$ such edges. The sites form a connected set whenever the sequence is nonempty, since a site other than $o$ needs an earlier toppling at a neighbour to receive a grain. Thus at most $m+1$ sites topple. In an infinite legal sequence some site would topple infinitely often. All its neighbours would have to do the same, since no site can hold more than $m$ grains. This propagates to the whole infinite cluster, contradicting the bound.

We recall the Abelian property of sandpiles~\cite{Dhar} in the form we need on the infinite cluster. Compare any legal sequence with any nonnegative integer counts that give stable heights. The proposed counts need not come from legal topplings. Just before the first toppling that would exceed the proposed count at a site, that site has fired equally often and its neighbours at most as often. Its height is at most its stable final height, a contradiction. This is the least action principle~\cite[Lemma~2.3]{FLP}. Comparing two stabilizations in both directions proves uniqueness of the counts. Moving all additions to the beginning preserves legality and the final heights. We can therefore use the single-source ball theorem for every partial record in~\eqref{sampling}.

\paragraph{The grain measure.}
Put $R=n^{1/d}$, $y_x=(x-o)/R$ and fix $K>b+1$. Write $B_s(v)$ for the Euclidean ball with centre $v$ and radius $s$, and $B_s=B_s(0)$. We use two conclusions of Bou-Rabee's Theorem~1.1~\cite{BR}, with the source uniformity of~\eqref{limit}. Eventually $\supp u_n$ and $\supp\eta_n$ lie in $B_{KR}(o)$, and
\begin{equation}\label{grains}
 \frac1n\sum_{x\in V}\eta_n(x)\delta_{y_x}
 \Longrightarrow \rho\,\ind_{B_b}(y)\,dy .
\end{equation}
In particular $\rho\omega_d b^d=1$. All sums below run over $V$ unless indicated otherwise.

\paragraph{The exit time.}
On a finite graph with a sink, Dhar's formula identifies the expected toppling count at each site after adding a grain to a stationary pile with an entry of the inverse reduced Laplacian~\cite[Theorem~2.18]{Jarai}. In the growing pile we must keep track of the grains left at the end. Let $\tau(x)$ be the mean time for the walk from $x$ to leave $V\cap B_{KR}(o)$. It solves $-\Delta_V\tau=1$ there and vanishes outside. By symmetry of the open bonds and the support bound,~\eqref{heights} gives the exact identity
\[
 L_n=-\sum_x u_n(x)\Delta_V\tau(x)
     = n\tau(o)-\sum_x\eta_n(x)\tau(x).
\]
The torsion estimate of~\cite{BR}, at radius $\ell=KR$, gives for some $\delta>0$, uniformly in the ball,
\[
 \frac{\tau(x)}{R^2}=\frac{K^2-|y_x|^2}{2d\kappa}+O_K(R^{-\delta}).
\]
This estimate requires the local random scales in the cube of half-side $4\ell$ about $o$ to be at most $\ell^\mu$ for a fixed $\mu>0$. The union of these cubes over the allowed sources fits in the cube of half-side $(C+4K)R$ about zero. By the stretched exponential tails in~\cite{BR} and a union bound, the failure probability is at most $A R^d\exp(-a_0 R^\nu)$ for some $A,a_0,\nu>0$. This is summable in $n$. Borel--Cantelli gives the claimed uniformity, first for integer $C$ and hence for all $C>0$.

Conservation cancels the $K^2$ terms and bounds the total error after division by $nR^2$ by $o(1)$. Since $|y|^2$ is bounded on $\overline B_K$,~\eqref{grains} gives
\begin{equation}\label{second}
 \frac{L_n}{nR^2}\longrightarrow
 \frac{\rho}{2d\kappa}\int_{B_b}|y|^2\,dy
 =\frac{\rho\omega_d b^{d+2}}{2(d+2)\kappa}=c .
\end{equation}

\section{How Much of the Count Lies Near the Source?}\label{profile}

Fix $0<t\le1$ and put $m=\lfloor tn\rfloor$. We use the same length scale $R=n^{1/d}$ at every addition. The limiting radius at time $t$ is then $B=B(t)=bt^{1/d}$. To count the topplings up to this time, define the cumulative measure
\[
 \mu_{n,t}=\frac{1}{nR^2}\sum_x u_m(x)\delta_{y_x}.
\]
By~\eqref{second}, its total mass tends to $c\,t^{1+2/d}$. Indeed $m^{1/d}/R\to t^{1/d}$, so for each fixed $t>0$ the sources under consideration satisfy $|o|\le 2Ct^{-1/d}m^{1/d}$ for large $n$. This change of constant applies to the odometer limit as well.

\paragraph{Away from the source.}
Let $\theta=\Prob(0\in V)$ be the cluster density and set $a=\theta\kappa$. Choose $\Gamma$ with $\Gamma'(r)=-1/(d\omega_d a r^{d-1})$ for $r>0$. In units of $R$, the radial profile of~\cite{BR} is
\begin{equation}\label{ft}
 F_t(r)=
 \begin{cases}
 t[\Gamma(r)-\Gamma(B)]+\dfrac{\rho}{2da}(r^2-B^2),&0<r<B,\\[4pt]
 0,&r\ge B .
 \end{cases}
\end{equation}
Indeed $F_t(r)=t^{2/d}F_1(r/t^{1/d})$ by integration of $\Gamma'$, also for $d=2$. Local uniform convergence of $m^{-2/d}u_m$ away from the source thus gives $R^{-2}u_m(x)=F_t(|y_x|)+o(1)$ on compact sets avoiding zero.

For every continuous compactly supported $g$, spatial ergodicity gives $R^{-d}\sum_x g(x/R)\to\theta\int g(y)\,dy$~\cite[eq.~(2.8)]{Fagg}. One can first count cluster vertices in boxes with rational endpoints and then approximate $g$. For $|v|\le C$, the translates $g(\cdot-v)$ have common compact support and a finite uniform $\varepsilon$-net. The normalized number of lattice sites there is bounded, so the same limit holds uniformly over these translates. Applying this to $g(y)=f(y)F_t(|y|)$ for a continuous test $f$ supported away from zero gives
\begin{equation}\label{away}
 \int f\,d\mu_{n,t}\longrightarrow\int_{\R^d}f(y)\theta F_t(|y|)\,dy .
\end{equation}
We may restrict tests to a compact ball since $u_m\le u_n$ and the final support is bounded after rescaling.

\paragraph{At the source.}
Differentiate~\eqref{ft} at fixed $r>0$. The coefficient of $B'(t)$ inside the ball is $-t\Gamma'(B)-\rho B/(da)=0$ since $\rho\omega_d B^d=t$. Both pieces agree at the boundary. Hence
\[
 \partial_t F_t(r)=\ind_{\{r<B\}}\int_r^B\frac{s^{1-d}}{d\omega_d a}\,ds,\qquad
 \int_{\R^d}\theta\partial_t F_t(|y|)\,dy
 =\frac{\theta}{d\omega_d a}\int_0^B\omega_d s^d s^{1-d}\,ds
 =\frac{B^2}{2d\kappa}.
\]
The second identity follows by integrating first over $|y|<s$. Set $F_0=0$. Since the derivative is nonnegative, Tonelli's theorem gives
\[
 \int_{\R^d}\theta F_t(|y|)\,dy
 =\int_0^t \frac{b^2 v^{2/d}}{2d\kappa}\,dv
 = c\,t^{1+2/d}=\lim_{n\to\infty}\frac{L_{\lfloor tn\rfloor}}{nR^2}.
\]
Any subsequential weak limit, even along moving sources, agrees with~\eqref{away} off zero. Its total mass leaves no atom at zero. Compact support and bounded mass give subsequential compactness, proving uniform weak convergence for every fixed $t$.

\paragraph{A second proof from the grain measure.}
Only~\eqref{grains} is needed from~\cite{BR} for the corollary. To see this, write $\nu_n$ for the measure in~\eqref{grains}, $\nu$ for its limit, $\mathsf S_v$ for the walk semigroup and $G_v$ for the heat semigroup with generator $\kappa\Delta$ on $\R^d$. By~\eqref{disp} below at $m=n$ with $s=0,2$, the measures $\mu_{n,1}$ have bounded masses and second moments. That bound uses only the finite size estimate of Section~\ref{total} and the heat kernel. Take any weakly convergent subsequence, with limit $\mu$.

For $f\in C_c^\infty(\R^d)$ put $f_R(x)=f(y_x)$. At fixed $v>0$,
\[
 \mathsf S_{vR^2}f_R(x)=G_v f(y_x)+o(1)
\]
uniformly for allowed sources and $y_x$ in compact sets. Barlow and Hambly~\cite[Theorem~1.1, (1.5)]{BH} prove a local limit theorem from the origin for the walk with total jump rate one. Here the starting point can move, and our walk has rate one per open edge. We use Dario and Gu~\cite[Theorem~1, (1.7)]{DG} with exponent $1/4$. The stretched exponential tail permits the same summable union bound as in Section~\ref{moments}. The time $vR^2$ eventually exceeds every relevant distance $O(R)$ as well as the random starting times. The kernel error summed over $O_f(R^d)$ targets is $O_{v,f}(R^{-1/2})$. The leading term is a lattice sum over $V$ with prefactor $1/(\theta R^d)$. The finite-net argument above, now with both $y_x$ and $o/R$ in compact sets, gives the Gaussian integral.

Integrate $\partial_v\mathsf S_{vR^2}f_R=R^2\Delta_V\mathsf S_{vR^2}f_R$ against the odometer weights and use~\eqref{heights}. Passing to the limit gives
\[
 \mu(f-G_h f)=\int_0^h(\delta_0-\nu)(G_v f)\,dv .
\]
Indeed both measure sequences are tight, and the integrand before passage to the limit is bounded by $2\|f\|_\infty$. To identify $\mu$, put $w=\theta F_1$. The outward flux of
$-\kappa\nabla w$ through a sphere tends to one as its radius decreases
to zero. At radius $b$ both the flux and $w$ vanish. Integrating
twice by parts on $\{\varepsilon<|x|<b\}$ and letting $\varepsilon$
decrease to zero therefore gives
\[
 -\kappa\int w\,\Delta g=g(0)-\nu(g)
\]
for smooth $g$. Here the inner boundary term involving $w$ times the
normal derivative of $g$ vanishes since
$\varepsilon^{d-1}w(\varepsilon)\to0$. Take $g=G_v f$ and integrate
in $v$ from zero to $h$. The measure $w\,dx$ satisfies the same
identity as $\mu$. Their difference $\tau$ thus satisfies
$\tau(f)=\tau(G_h f)$ for every $h>0$. Since
$\|G_h f\|_\infty\le(4\pi\kappa h)^{-d/2}\|f\|_1$ and $\tau$ is
finite, letting $h$ tend to infinity gives $\tau(f)=0$.
This recovers the full measure and its mass. Rescaling at $m=\lfloor tn\rfloor$ gives the result for every fixed $t>0$. With this proof the compact spatial cutoff used in the next section can be removed by tightness, since $\mu_{n,t}\le\mu_{n,1}$.

\section{The Time and Relative Position of a Toppling}

Subtracting two cumulative counts selects the topplings in a time interval. For $0\le s<t\le1$ and bounded continuous $f$, the sampling rule~\eqref{sampling} gives
\[
 \E_o\!\left[\ind_{\{s<M/n\le t\}} f((X-o)/R)\right]
 =\frac{nR^2}{L_n}\int f\,d(\mu_{n,t}-\mu_{n,s}),
 \qquad \mu_{n,0}=0 .
\]
The right side converges to $c^{-1}\int_s^t\int f(y)\theta\partial_v F_v(|y|)\,dy\,dv$. A continuous test on $[0,1]\times\overline B_K$ can be approximated uniformly by freezing its time argument on each interval of a fine partition. Thus the joint limit has density $\theta\partial_t F_t(|y|)/c$. In particular the limiting time $T$ satisfies
\[
 \Prob(T\le t)=t^{1+2/d},\qquad T\ \stackrel{\rm law}{=}\ U_0^{d/(d+2)} .
\]

At time $t>0$ divide $\theta\partial_t F_t$ by its spatial integral $B^2/(2d\kappa)$. For the relative radius $z=|y|/B$, the spherical shell contributes $d\omega_d B^d z^{d-1}\,dz$. The resulting density is
\[
 h(z)=2d\,z^{d-1}\int_z^1 s^{1-d}\,ds
     =\int_z^1 (2s)\,\frac{d z^{d-1}}{s^d}\,ds,\qquad 0<z<1 .
\]
This density has a simple geometric interpretation. Draw $S=\sqrt{U_1}$ with density $2s$ on $(0,1)$ and choose a point uniformly in the ball of radius $S$. Its radius is $S U_2^{1/d}$ and its direction $D$ is uniform and independent. This law is the same at every positive $t$. The map $(t,y)\mapsto(t,y/(bt^{1/d}))$ is continuous at every such $t$, and $T$ has no atom at zero. Applying the map along any sequence of allowed sources proves the uniform joint convergence in~\eqref{limit}.

In the plane the squared relative radius has law $U_1U_2$ and $\Prob(T>1/2)=1-(1/2)^2=3/4$. This proves the corollary.\hfill$\square$

\section{How Strongly Can Early Additions Be Weighted?}\label{moments}

Weighting early additions more heavily brings a difficulty that depends on the choice of source. For a fixed source, the shape bound controls the relative radii for all large $m$. The finitely many earlier piles each have bounded radii. When the source can move, $|o|\le Cn^{1/d}$ gives little control on $|o|/m^{1/d}$ for small $m$. We estimate the displacement of the walk up to a time when it has little chance of being in the toppled set.

Recall the rescaled time and relative radius in~\eqref{limit}. Alongside them, we record the growth exponent of the total count and the moments of the limiting relative radius.
\[
 T_n=\frac{M}{n},\qquad Z_n=\frac{|X-o|}{bM^{1/d}},\qquad
 \alpha=1+\frac2d,\qquad
 g_s=\frac{2d}{(2+s)(d+s)}\quad(s\ge0).
\]
We take $Z_n^0=1$, including for topplings at the source.

\begin{moments}
Under the assumptions of the corollary, almost surely, with the same uniformity over sources as in~\eqref{limit}, for $s\ge0$ and real $\gamma$,
\[
 \lim_{n\to\infty}\E_o[T_n^{-\gamma} Z_n^s]=
 \begin{cases}
 \dfrac{\alpha}{\alpha-\gamma}\,g_s,&\gamma<\alpha,\\[4pt]
 +\infty,&\gamma\ge\alpha.
 \end{cases}
\]
In particular $\E_o Z_n^2\to d/[2(d+2)]$. For each fixed source the divergence at the threshold satisfies
\[
 \E_o[T_n^{-\alpha} Z_n^s]\sim \alpha g_s\log n .
\]

More generally, put $V_n=\log M/\log n$, $P_n=(X-o)/(bM^{1/d})$ and $P=U_1^{1/2}U_2^{1/d}D$.
If $\gamma_n=\alpha+\lambda/\log n$, then for a fixed source and each continuous $f$ on $\R^d$,
\begin{equation}\label{shift}
 \frac{\E_o[T_n^{-\gamma_n} f(P_n)\ind_{\{V_n\le v\}}]}{\log n}
 \longrightarrow
 \alpha\,\E[f(P)]\int_0^v e^{\lambda(1-u)}\,du .
\end{equation}
The convergence is uniform for $0\le v\le1$ and $\lambda$ in any fixed compact interval.
\end{moments}

\begin{proof}
Write $D_m=\{x:u_m(x)>0\}$, and let $Y_v$ be the walk of Section~1 that crosses each open edge at rate one. We denote its law and expectation from $x$ by $\mathsf P_x,\mathsf E_x$. Let $\sigma_m$ be its exit time from $D_m$. If $D_m$ is nonempty it contains $o$ and has at most $m+1$ vertices by Section~\ref{total}. For any nonnegative $f$ on $D_m$,
\begin{equation}\label{killed}
 \sum_x u_m(x)f(x)\ \le\
 m\,\mathsf E_o\int_0^{\sigma_m} f(Y_v)\,dv .
\end{equation}
Indeed the function $w(x)=\mathsf E_x\int_0^{\sigma_m}f(Y_v)\,dv$ solves $-\Delta_Vw=f$ in $D_m$ with zero exterior values. Summation by parts gives $m w(o)-\sum_x\eta_m(x)w(x)$ on the left of~\eqref{killed}. We extend $f$ by zero outside $D_m$. For $D_m$ empty all counts vanish.

\paragraph{Return to the toppled set.}
Connectivity and $|D_m|\le m+1$ put every $D_m$, $m\le n$, inside $B_{2n}(o)$. Barlow~\cite{Barlow} proved heat kernel bounds for the walk with constant total jump rate. Here we use the variable-speed version in Dario and Gu~\cite[Definition~3.1 and Theorem~4]{DG}. The exceptional starting time at each vertex has a stretched exponential tail. A union bound over $V\cap B_{(C+3)n}$ gives failure probability at most $C' n^d\exp(-c' H_n^\beta)$ for some $\beta>0$ at $H_n=(\log n)^A$. Fix $A>1$ with $A\beta>1$. Almost surely, for all large $n$, from every such $x$, at all times $v\ge H_n$ and for every $y\in V$, with $r=|x-y|$,
\[
 \mathsf P_x(Y_v=y)\le C_1v^{-d/2}
 \exp\bigl(-c_1\min\{r^2/v,r\}\bigr).
\]
Write $p_t(x,y)$ for the symmetric transition kernel and $\mathsf S_t$
for its semigroup. We can obtain the moment bound directly from the
walk on $V$. Put $h=\max\{H_n,B_s m^{2/d}\}$ with $B_s$ sufficiently
large. For every $y\in D_m$,
\[
 \mathsf P_y(Y_h\in D_m)
 \le C_1(m+1)h^{-d/2}\le 2^{-1-s}.
\]
Only the position at this one time matters. A walk that has left the set and returned contributes to the probability on the left.

\paragraph{Displacement.}
Summing the heat kernel estimate over shells gives
$\mathsf E_y|Y_v-y|^s\le C_s v^{s/2}$ for $v\ge H_n$. Up to distance
$v$ the Gaussian sum has scale $\sqrt v$ and the remaining exponential
tail is bounded. For $0\le v<H_n$, the number of jumps is dominated by
a Poisson variable of mean $2dH_n$, giving the bound $C_s H_n^s$.

Write $U_s=\sum_x u_m(x)|x-o|^s$. The support has at most $m+1$
sites, so we can subtract a multiple of $U_s$ from both sides of
an inequality. Integrating
$\partial_t\mathsf S_t u_m=\mathsf S_t(\eta_m-m\delta_o)$ gives
\begin{equation}\label{duhamel}
 u_m(x)=\mathsf S_hu_m(x)+m\int_0^h p_v(x,o)\,dv
             -\int_0^h\mathsf S_v\eta_m(x)\,dv .
\end{equation}
Drop the last, nonpositive term and sum over $x\in D_m$. The return
bound gives $U_0\le U_0/2+mh$, hence $U_0\le 2mh$.
Now multiply by $|x-o|^s$ before summing. In the first term use
$|x-o|^s\le 2^s(|x-y|^s+|y-o|^s)$. The part containing $|y-o|^s$
costs at most $U_s/2$ by the choice of $h$. Splitting the time integral
at $H_n$ gives
\begin{align}
 U_s &\le \tfrac12 U_s+C_s h^{s/2} U_0
          + C_s m\big(H_n^{1+s}+h^{1+s/2}\big),\notag\\
 U_s &\le C'_s m\left(H_n^{1+s}+m^{(2+s)/d}\right).\label{disp}
\end{align}
\paragraph{The first fraction of the record.}
On $m/2<M\le m$ we can bound the number of topplings at each site by $u_m(x)$. By~\eqref{disp} and $L_n\sim cn^\alpha$,
\begin{align}
 \E_o\!\left[T_n^{-\gamma}Z_n^s\ind_{\{m/2<M\le m\}}\right]
 &\le \frac{C_{s,\gamma}}{n^\alpha}
       \left(\frac nm\right)^\gamma m^{-s/d}
       \sum_x u_m(x)|x-o|^s\notag\\
 &\le C_{s,\gamma}\left(\frac mn\right)^{\alpha-\gamma}
       \left(1+\frac{H_n^{1+s}}{m^{(2+s)/d}}\right).\label{dyadic}
\end{align}
Take $\gamma<\alpha$. Starting from $m=\lfloor\varepsilon n\rfloor$, replace $m$ successively by $\lfloor m/2\rfloor$. For $m\ge H_n^d$ the parenthesis is bounded by two, and the geometric sum is $O_{s,\gamma}(\varepsilon^{\alpha-\gamma})$. For smaller $m$ the sum is at most a fixed power of $\log n$ times $n^{\gamma-\alpha}$, which tends to zero.

On $T_n>\varepsilon$ the rescaled radii are uniformly bounded by $K/(b\varepsilon^{1/d})$, and the limiting law has no mass at the cutoff. The corollary gives the limiting expectation on this interval as
\[
 \E[U_1^{s/2}U_2^{s/d}]\int_\varepsilon^1\alpha t^{\alpha-1-\gamma}\,dt
 =g_s\int_\varepsilon^1\alpha t^{\alpha-1-\gamma}\,dt .
\]
Letting $\varepsilon\downarrow0$ proves the finite limit. For $\gamma\ge\alpha$ the same truncated expectation is a lower bound tending to infinity.

\paragraph{Addition times near the threshold.}
Fix the source $o$. Let $W_j$ sum $f$ of the relative position over all topplings through addition $j$, using the radius at each addition. The fixed-source bound on relative radii and~\eqref{limit} give $W_j=cj^\alpha(\E[f(P)]+o(1))$. With $W_0=0$ and $k=\lfloor n^v\rfloor$, summation by parts gives
\[
 \sum_{j=1}^k j^{-\alpha}(W_j-W_{j-1})
 = k^{-\alpha}W_k+
   \sum_{j=1}^{k-1} W_j\bigl(j^{-\alpha}-(j+1)^{-\alpha}\bigr).
\]
The first term stays bounded and the summand is $(c\alpha\,\E[f(P)]+o(1))/j$. Multiplication by $n^\alpha/(L_n\log n)$ proves~\eqref{shift} for $\lambda=0$ at each $v>0$, since $\log k/\log n\to v$. At $v=0$ the sum has just one term and the limit is zero.

The case $f=1$, $v=1$, $\lambda=0$ gives bounded total mass after division by $\log n$. The relative positions for this source lie in a fixed ball, so $f(P_n)$ is bounded. We can therefore approximate the additional factor $T_n^{-\lambda/\log n}=e^{\lambda(1-V_n)}$ by step functions of $V_n$. This proves~\eqref{shift} pointwise. On a compact interval of $\lambda$ the factors are uniformly Lipschitz in $\lambda$, so a finite grid gives uniformity in that parameter. Between consecutive grid points in $v$, the change in the integral is bounded by a constant times the mass of that interval for $f=1$ and $\lambda=0$. These masses tend to $\alpha$ times the interval lengths. Refining the grid gives the asserted uniformity in $v$, also for signed $f$.

Taking $f(x)=|x|^s$, $v=1$ and $\lambda=0$ proves the logarithmic equivalent. Dividing~\eqref{shift} by its case $f=1$, $v=1$ gives the joint law under normalized weights $T_n^{-\gamma_n}$. Logarithmic time then has limiting density proportional to $e^{-\lambda v}$ on $[0,1]$ and is independent of the limiting relative position.
\end{proof}

\section{Choosing the Source After Seeing the Cluster}\label{moving}

The first few avalanches from the tip of a long path may stay on that path if it meets the rest of the cluster at only one end. How much can the choice of source change the critical moment? Denote the set of allowed sources and the moment at each source by
\[
 \mathcal O_n(C)=\{o\in V:|o|\le Cn^{1/d}\},\qquad
 A_n(o,s)=\E_o[T_n^{-\alpha}Z_n^s].
\]

\begin{sources}
For any fixed choice of distance constant $b>0$, almost surely, for every $C>0$ and $s\ge0$,
\[
 \min_{o\in\mathcal O_n(C)} A_n(o,s)\asymp\log n ,
\]
and
\begin{equation}\label{lower}
 \max_{o\in\mathcal O_n(C)} A_n(o,s)\asymp(\log n)^{\beta_s},
 \qquad
 \beta_s=
 \begin{cases}
 (2d-3+s(d-2))/(d-1),&0\le s<d-2,\\
 (2+s)(1-1/d),&s\ge d-2 .
 \end{cases}
\end{equation}
Here $\asymp$ bounds the ratio above and below by positive constants for all large $n$. These orders are unchanged if $\alpha$ in the weight is replaced by $\gamma_n$ with $\lambda$ in a fixed compact interval.

The exponent exceeds one unless $d=2$ and $s=0$. Even in that case there are two sequences of sources $o_n,o'_n\in\mathcal O_n(C)$ and a deterministic $a_*>0$ such that, for each $\lambda\in\R$ and $0<v\le1$,
\begin{equation}\label{two}
 \frac{\E_{o_n}[T_n^{-\gamma_n}\ind_{\{V_n\le v\}}]
      -\E_{o'_n}[T_n^{-\gamma_n}\ind_{\{V_n\le v\}}]}{\log n}
 \longrightarrow a_*e^\lambda .
\end{equation}
Thus the critical asymptotic for a fixed source fails uniformly in every dimension.
\end{sources}

\subsection{A Lower Bound at Every Source}

We first show that $L_n\asymp n^\alpha$ uniformly, without the ball theorem. The upper bound follows from~\eqref{disp}, whose proof uses only the finite bound on $|D_m|$ and the heat kernel. For the lower bound we count topplings in an annulus. Put $R_m=m^{1/d}$ and use~\eqref{duhamel} at time $t$.
Let $H_n^d\le m\le n$. Choose $\delta>0$ so small that $2d|V\cap B_{\delta R_m}(o)|\le m/8$ for all large $n$. Set $t=\zeta R_m^2$ with $\zeta>0$ small. Throughout $[t/2,t]$ the second moment bound of Section~\ref{moments} puts the walk inside $B_{\delta R_m}(o)$ with probability at least $3/4$, since $t/2\ge H_n$ eventually. Now choose $\delta'>0$ smaller still. The heat kernel bound $C_1 v^{-d/2}$ gives probability at most $1/4$ in $B_{\delta' R_m}(o)$ on the same interval. Summing the identity over the intervening annulus gives at least $mt/4-mt/8=mt/8$ topplings there, since $\eta_m\le 2d$. Taking $m=n$ proves the required lower bound.

By~\eqref{disp} the count through $\lfloor m/B\rfloor$ is at most $C' m^\alpha(B^{-\alpha}+1/(BH_n))$. Fix an integer $B$ large enough to leave at least $mt/16$ annular topplings on $m/B<M\le m$. Each has relative radius at least $\delta'/b$. Thus every such block contributes at least a positive constant to $A_n(o,s)$. Taking powers of $B$ between $H_n^d$ and $n$ gives the lower bound for the minimum. At any one fixed source,~\eqref{disp} with $n=m$ bounds $\sum_xu_m(x)|x-o|^s$ by $O_s(m^{1+(2+s)/d})$ for all large $m$. Summing over dyadic blocks and adding the finitely many earlier contributions gives the matching upper bound for the minimum. The shift multiplies every weight by $e^{\lambda(1-V_n)}$, bounded above and away from zero on compact intervals of $\lambda$.

\subsection{The Tip and Midpoint of a Path}

\begin{proof}[Tip lower bound and planar difference]
The first step is to find a straight path in the infinite cluster.
Cosco, Seroussi and Zeitouni~\cite[Definition~5.2 and Lemma~5.6]{CSZ} prove that the cluster contains arbitrarily long paths whose internal vertices have degree two. Nitzschner~\cite[Lemma~4.1]{Nitz} obtains logarithmic lengths in $d\ge3$ in the study of directed polymers. We give a construction that also covers $d=2$. It matters here that the path is straight, since $Z_n$ uses Euclidean distance.

Fix $p_c(d)<p'<p$. For dyadic $L$ consider the disjoint regions
\[
 Q_L=[L,2L)\times[0,L)^{d-1},\qquad
 k=2\lfloor \varepsilon\log L/2\rfloor ,
\]
where $\varepsilon>0$ will be small. For large $L$, tile all but $O_d(kL^{d-1})$ sites in $Q_L$ with disjoint translates of
$\{0,\ldots,k+1\}\times\{-1,0,1\}^{d-1}$. In local coordinates open all bonds internal to a box except the transverse bonds at $(i,0)$ for $1\le i\le k$ and the bond from $(k,0)$ to $(k+1,0)$. Call this pattern $F$. The sites $1,\ldots,k$ on the axis have all their neighbours in the box. They form a path attached only at site $0$, with a tip of degree one at $k$. The box stays connected. Every off-axis line reaches the face at zero and the last axial site $(k+1,0)$ has a transverse neighbour.

To ensure membership in $V$, we couple two percolation fields. Start with independent uniform marks on the bonds, using threshold $p'$ for the lower field. Independently of these marks, switch each box on independently with probability
\[
 \delta=(p-p')q^N,\qquad q=\min(p,1-p),\qquad N=d\,3^{d-1}(k+2).
\]
Here $N$ bounds the number of internal bonds. Let $\mu$ be their product law at parameter $p$. In the upper field use $F$ in each switched box. Elsewhere in the tiling sample the internal bonds successively with law
$\nu=(\mu-\delta\,\delta_F)/(1-\delta)$, where $\delta_F$ is point mass at $F$.
This is a probability law since $\mu(F)\ge q^N$. Given any prefix $B$ of outcomes, the next conditional open probability under $\nu$ is at least
\[
 \frac{p\mu(B)-\delta}{\mu(B)}\ge p',
\]
because $\mu(B)\ge q^N$. Use the same marks with these conditional thresholds, and threshold $p$ on bonds outside the internal sets. The upper field has independent bonds with parameter $p$. Every lower open edge survives or has both endpoints connected inside a switched box. Thus the entire lower infinite cluster lies in the upper one.

By spatial ergodicity the lower infinite cluster has $(\theta(p')+o(1))L^d$ sites in $Q_L$, where $\theta(p')>0$ is its density. This follows by subtracting counts in two rectangles anchored at zero. At least $c_1 L^d/k$ boxes therefore meet it for all large dyadic $L$. Conditional on the lower field the switches remain independent. Choose $\varepsilon$ so small that $\delta\ge L^{-d/2}$ eventually. Whenever this many boxes meet the lower cluster, the conditional probability of missing them all is at most $\exp(-c_1L^{d/2}/k)$. The bound is summable. Almost surely every sufficiently large $Q_L$ therefore contains such a path on the upper infinite cluster. This conclusion concerns the upper field alone.

Take the largest dyadic $L$ with $\sqrt{d+3}\,L\le Cn^{1/d}$. The path lies in the allowed source region and has even length
\begin{equation}\label{length}
 k=(\varepsilon/d)\log n+O_C(1).
\end{equation}

\smallskip\noindent\textit{Starting at the tip.}\enspace
At addition $m<k$ the site at distance $i$ from the tip topples $(m-i)_+$ times, leaving one grain at each distance $1,\ldots,m$ and none elsewhere. Indeed, assume the stated configuration after $m-1$ additions, starting from the empty pile. The proposed counts produce the stated stable heights, so they bound the actual counts $w_i$ from above by least action. Stability at the tip forces $w_0\ge1+w_1$. Each site with $1\le i<m$ started with one grain, so $2w_i\ge w_{i-1}+w_{i+1}$. The successive differences $w_i-w_{i+1}$ are therefore at least one up to $i=m-1$. This gives the reverse bound.

Restrict to $k/2\le m<k$ and $m/4\le i\le m/2$. These additions and sites account for at least a constant times $k^3$ topplings. Each has $Z_n\ge c_2 k^{1-1/d}$. By~\eqref{disp}, $n^\alpha/L_n$ stays bounded below, so the tip contributes at least a constant times
\[
 k^{3-\alpha+s(1-1/d)}=k^{(2+s)(1-1/d)}
\]
to $A_n(o,s)$. This gives the lower bound in~\eqref{lower} for $s\ge d-2$.

\smallskip\noindent\textit{The planar coefficient.}\enspace
Use the tip $k$ and the midpoint $r=k/2$ of the same path as our two sources, now indexing sites from the attachment. Write $L_m(z)$ for the cumulative count from source $z$ and $D_m=L_m(k)-L_m(r)$. For $m<k$ the midpoint pile evolves as on the infinite line. The final heights and total count on the line are recorded by Hopkins, McConville and Propp~\cite[Lemma~4 and Proposition~5]{HMP} for indistinguishable chips. We recall the argument to check that the waves stay clear of both endpoints. After $2h$ additions the pile has one grain at each distance $1,\ldots,h$ on either side, leaving the centre empty. The next odd addition fills this hole. To check the even addition, fire the centre and then both sides out to distance $h-1$. The endpoints at distance $h$ each gain one grain and the inner pile repeats the operation with radius reduced by one. The waves have total size $1+3+\cdots+(2h-1)=h^2$. Since $h<r$, they avoid both ends of the path. Hence
\begin{equation}\label{early}
 D_m-D_{m-1}=\frac{m(m+1)}2-\ind_{\{m\ {\rm even}\}}\frac{m^2}{4},
 \qquad 1\le m<k .
\end{equation}

For $m\ge k-1$ place all $m$ grains at $z\in\{r,k\}$ and first stabilize the path while holding back all topplings at site $0$. The proposed counts on the path are
\[
 w_i=m\min(i,z)-ik+\frac{i(i+1)}2,\qquad 0\le i\le k .
\]
For $i\le z$ they are at least $i(i-1)/2$. For $i\ge z$ they are at least $w_k=mz-k(k-1)/2\ge0$. Taking differences, including the degree-one condition at $k$, gives height one on $1,\ldots,k-1$ and zero at $k$. These are the largest stable heights. Least action bounds the legal counts above by $w$. The difference of the legal counts and $w$ is superharmonic on the path with zero boundary value at $0$, since the actual final heights are at most the proposed ones. The minimum principle gives the reverse inequality.

Both sources therefore send $w_1=m-k+1$ grains to the attachment and leave exactly the same configuration. All remaining topplings can be performed identically. Subtracting the two path counts gives
\[
 D_m=m\sum_{i=r+1}^k(i-r)=\frac{m r(r+1)}2,\qquad m\ge k-1 .
\]
The overlap at $k-1$ determines the increment at $k$. For $d=2$ the critical power is two. By~\eqref{early},
\begin{align*}
 \sum_{m=1}^n\frac{D_m-D_{m-1}}{m^2}
 &=\frac{k-1}{2}+\frac12\sum_{m=1}^{k-1}\frac1m
   -\frac{r-1}{4}+\frac{r(r+1)}2\sum_{m=k}^n m^{-2}\\
 &=\frac{k}{2}+\frac12\log k+O(1+k^2/n).
\end{align*}
All the summands on the left are nonnegative. Those beyond $k^2$ sum to $O(1)$. For fixed $v>0$ the cutoff $n^v$ eventually exceeds $k^2$, and the extra factor $e^{\lambda(1-\log m/\log n)}$ is $e^\lambda+o(1)$ uniformly up to $k^2$. The weighted difference with this cutoff is thus $e^\lambda k/2+o(k)$.

It remains to normalize the two records separately. By~\eqref{disp} at $s=0$, $L_m(z)=O(m(H_n+m))$. Summation by parts gives
$\sum_{m\le n}m^{-2}(L_m(z)-L_{m-1}(z))=O(H_n+\log n)$, also an upper bound up to a constant for the tilted and truncated sum. The two factors $n^2/L_n(z)$ are bounded and differ by $O(k^2/n)$ by the exact formula for $D_n$ and the uniform lower bound on $L_n$. Replacing one by the other therefore costs $o(1)$. Under~\eqref{limit}, both factors tend to $1/c$, so the full path and~\eqref{length} give~\eqref{two} with $a_*=\varepsilon/(4c)$.

We can obtain a deterministic gap even without~\eqref{limit}. Keep the tip $k$ and take the midpoint $k-h$ of the terminal segment of length $2h$, with $1\le h\le k/2$. This segment has a single attachment at $k-2h$. The calculation above permits any exterior at the attachment. Uniformly in $h$, the unnormalized difference without tilt or cutoff is $h+O(1+\log k+k^2/n)$, and the part beyond $k^2$ is $O(1)$. Thus the left side of~\eqref{two} for these two sources is
\[
 e^\lambda\,\frac{n^2}{L_n(k)}\frac{h}{\log n}+o(1),
\]
with the same normalization error estimate. The error is uniform for $\lambda$ in compact intervals and $v$ bounded away from zero. Since $L_n(k)/n^2$ is bounded above and below by deterministic positive constants, choose a fixed $a_*>0$ small enough that
$h=\lfloor a_* \log n\, L_n(k)/n^2\rfloor$ lies between $1$ and $k/2$ eventually. This proves~\eqref{two} for the selected pair. At $v=0$ only the first addition is included, so the difference divided by $\log n$ tends to zero.
\end{proof}

The normalized distribution of logarithmic time also changes. Give each toppling weight $T_n^{-\alpha}$ and divide by the sum of the weights. At the tips above, the first $k$ additions have $V_n=o(1)$ and contribute at least a constant times $k^{2-2/d}$ to $\E_o T_n^{-\alpha}$. For any fixed $v>0$, summing~\eqref{dyadic} over $m\ge n^v$ bounds the contribution from $V_n>v$ by $C_3\log n$ with $C_3$ independent of $v$. Thus $V_n$ tends to zero in probability for $d>2$. In the plane the limiting lower probability of $V_n\le v$ is bounded below by the same positive constant for every $v>0$. This excludes the uniform distribution predicted for a fixed source. The same argument applies for fixed $\lambda$ since the additional factor is bounded above and below by positive constants.

\paragraph{Two normalized laws in the plane.}
Does the difference persist when each source has its own normalization? Take the
pair in~\eqref{two} and set $\lambda=0$. For the tip let
\[
 E_n=\frac{\E_{o_n}[T_n^{-2}\ind_{\{V_n\le1/2\}}]}{\log n},
 \qquad D_n^*=\frac{\E_{o_n}[T_n^{-2}]}{\log n}.
\]
Write $E_n',D_n'$ for the corresponding quantities at the midpoint.
Both $E_n-E_n'$ and $D_n^*-D_n'$ tend to $a_*$. By~\eqref{lower}
both totals are at most a deterministic $M$ eventually. Also
$D_n'-E_n'\ge c>0$ eventually. Indeed, the blocks $m/B<j\le m$
used for the minimum still number at least a constant times $\log n$
if we keep only $m=B^i\le n$ with $m/B>\sqrt n$. Consequently
\[
 E_nD_n'-E_n'D_n^*
 = (E_n-E_n')(D_n'-E_n')
   + E_n'\big[(E_n-E_n')-(D_n^*-D_n')\big].
\]
The second term tends to zero. Thus, for all large $n$,
\[
 \frac{E_n}{D_n^*}-\frac{E_n'}{D_n'}\ge
 \frac{a_*c}{4M^2}.
\]
Even after each record is normalized to a probability law, the
probability of a toppling in the first $\lfloor\sqrt n\rfloor$
additions separates the two sources.

\subsection{A Chamber Beyond the Source}

Suppose $d\ge3$. We can increase the number of early topplings by putting a chamber at one end of the path. Prescribing the bonds on the walls of a cube of side $l$ costs only $O_d(l^{d-1})$ bonds, whereas the cube can hold order $l^d$ sites. We use $k$ as in~\eqref{length}, decreasing $\varepsilon$ if necessary, and set
\[
 l=\lfloor k^{1/(d-1)}\rfloor,\qquad J=l^d .
\]
In local coordinates the path runs from $0$ to $2k e_1$, with the source at $k e_1$. Its last vertex is a corner of $\Lambda=2k e_1+\{0,\ldots,l\}^d$. We require the following pattern.
\begin{itemize}
\item Open the axial path and close all transverse bonds at its internal vertices. Open the bonds along the vertex boundary of $\Lambda$ (the vertices on its faces). Close every bond leaving $\Lambda$ except the incoming axial bond.
\item On the vertex boundary of the cube enlarged by one lattice unit on every side, open all bonds avoiding the penultimate path vertex $(2k-1)e_1$. For each $j=2,\ldots,d$ open the two parallel paths from $\pm e_j$ to $(2k-1)e_1\pm e_j$, and their bonds to $0$ at the starting end.
\end{itemize}
Both endpoints of every prescribed closed bond are connected by prescribed open bonds. Indeed the enlarged boundary with one vertex removed is connected, and the parallel paths join it to $0$. The inner boundary is connected to $0$ by the axial path. The number of prescribed bonds is at most $C_d k$. In the coupling above take $\mu$ on just these bonds, with $N=\lceil C_d k\rceil$. All other bonds use the original marks at threshold $p$ in the upper field. Every lower open connection is still preserved.

\paragraph{Sites in the chamber.}
In the lower field, call a site $x$ good if it belongs to the infinite
cluster and, for every integer $r\ge1$, can leave $x+[-r,r]^d$ in
at most $Kr$ open steps. We can choose a deterministic $K$ so that
good sites have positive density. Indeed, on the event that the origin
percolates, an infinite path reaches each successive shell of sup
radius $r+1$. The chemical distance from the origin to any such
point is eventually at most a fixed multiple of $d(r+1)$, by
Antal and Pisztora~\cite[Corollary~1.3]{AP}. Enlarging the constant
to cover the finitely many smaller radii gives a finite random bound.
Taking the union over integer $K$ and applying ergodicity proves the
claim.

For a good site in $\Lambda$, take $r=l$ and stop the walk at its
first visit to a face of $\Lambda$. This takes at most $Kl$ steps.
None of these steps uses a prescribed bond. After switching, the
site therefore remains in the infinite cluster and can reach the source
in $O(k)$ steps via the wall and the axial path.

Tile $Q_L$ with cubes of side $B_0 k$, leaving $O_d(B_0 k L^{d-1})$
sites. Choose $B_0$ large enough that removing strips of width $4k$
along every face still leaves at least $cL^d$ good sites for all
large dyadic $L$. At least $c'(L/k)^d$ cubes then contain
$c''k^d$ or more retained good sites each. Place the pattern by a
uniform choice among the integer translations that fit in each cube, independently between cubes
and independently of the switches and lower field. For each retained
site, all $(l+1)^d$ positions in the chamber are possible and there
are $O_d((B_0 k)^d)$ translations. Thus in each of these cubes the
expected number of good sites in the chamber is at least $c_3 J$,
conditional on the lower field. The count is at most $(l+1)^d$, so
the probability of at least $c_3 J/2$ good sites is bounded below.

Take $\varepsilon$ small enough that $\delta\ge L^{-d/2}$ eventually.
For almost every lower field the probability that none of the cubes
both switches on and meets this count is eventually at most
$\exp(-c_4 L^{d/2}/k^d)$. These probabilities are summable.
By Borel--Cantelli and Fubini we may fix the translations so that
almost every pair of lower field and switches succeeds at all large
dyadic scales. Apply the coupling with these fixed translations.
Its upper marginal is Bernoulli percolation at $p$. Almost surely
it has the required chambers, each with at least $c_5 J$ sites
within $C_5 k$ open steps of the source.

\paragraph{Topplings in the chamber.}
Take $m=\lceil B_1 J\rceil$ with $B_1$ a sufficiently large constant. At most $C_6 J$ grains can remain on the path (excluding $0$) and in the chamber by stability. Across each of the first $k$ path bonds the net number of grains passing towards $0$ is therefore at least $m-C_6J$, by conservation on the side containing the source. This number is the difference of the two odometers. It follows that $u_m(k e_1)\ge k(m-C_6J)$.

On the other side of the source every odometer difference across a bond is at most $C_6J$ in absolute value. Indeed this finite branch has the source as its sole boundary vertex. The maximum principle gives $u_m\le u_m(k e_1)$ there. For a bond with unequal values, sum $\Delta_Vu_m=\eta_m$ over the sublevel set in the branch up to the smaller value. All boundary differences are nonnegative, one is the given drop, and the sum is at most $C_6J$. This also covers the bond to the source. Taking $B_1$ large now gives $u_m(x)\ge km/2$ on the $c_5 J$ chamber sites just found.

Each of these sites is at Euclidean distance at least $k$ from the source. Every addition through $m$ receives at least the weight at $m$. Since $n^\alpha/L_n$ stays bounded below uniformly, this gives
\[
 A_n(o,s)\ \ge\ c_s J k m\, k^s m^{-\alpha-s/d}
 \ \asymp\ k^{(2d-3+s(d-2))/(d-1)} .
\]
Subtracting the tip exponent gives $(d-2-s)/(d(d-1))$. The chamber gives the stronger lower bound precisely when $s<d-2$.

\section{An Upper Bound over All Sources}\label{maxupper}

Write $q=\log n$ and $N=q^{d/(d-1)}$. Small sets with few outgoing bonds can trap the walk. Delmotte and Rau~\cite[Corollary~2.2 and Proposition~2.4]{DR} use the sizes of the level sets of a killed Green function to estimate exit times. We apply the same idea to the odometer, whose equation also contains the final grain distribution. To control the distance of a toppling we need estimates on both the volume and the diameter of a level set.

\paragraph{Geometry at logarithmic distances.}
Almost surely, for all large $n$, every finite open-connected $S\subset V\cap B_{(C+4)n}$ satisfies
\begin{equation}\label{iso}
 |\partial_E S|\ge c_0\max\{|S|^{1-1/d},\operatorname{diam}S\}
 \quad\text{if}\quad |S|\ge C_0 N\ \text{or}\ \operatorname{diam}S\ge C_0 q,
\end{equation}
where $\partial_E$ counts open bonds leaving $S$ and diameter is Euclidean. Pete~\cite[Corollary~1.3]{Pete} gives the volume bound for large sets. We include the block argument for both tests.

Partition the lattice into cubes of fixed side $a$ (in sites), indexed by $\Z^d$. Let $I$ be the connected set of cubes meeting $S$. Its exterior vertex boundary $J$ consists of indices adjacent to $I$ which can reach infinity outside $I$. It is connected if we allow steps of length one in the sup norm~\cite[Section~2, property (b)]{Pete}. This also follows from Tim\'ar's boundary theorem~\cite[Theorem~3]{Timar}, since nearest-neighbour connectivity implies connectivity with these steps. Let $\pi_i$ omit the $i$th coordinate. Following each line parallel to the $i$th axis past its last point of $I$ gives $|\pi_i I|\le |J|$. Apply the Loomis--Whitney inequality~\cite{LW} to the union of open unit cubes indexed by $I$. It gives $|I|^{d-1}\le\prod_{i=1}^d|\pi_i I|\le |J|^d$, hence $|J|\ge |I|^{1-1/d}$. Since $I$ is connected and $d\ge2$, a projection retaining the longest coordinate range also gives $|J|\ge c_d\operatorname{diam}(S)/a$.

At each boundary block use Barlow's event $R(Q)$~\cite[Section~2, Lemma~2.8]{Barlow} for a surrounding cube of side $4a$ centred at the block, rounding the centre to a lattice point. On this event the crossing cluster in Barlow's enlarged cube $Q^+$ meets the block, whose side in Barlow's convention is $a-1\ge a/2$. It connects in $Q^+$ to any open path there of sup diameter greater than $4a/8$. An adjacent block contains a point of $S$ within sup distance $3a/2$ of the rounded centre. When $\operatorname{diam}S$ is sufficiently large compared with $a$, follow a path in $S$ from that point through its first vertex outside $Q$. This vertex lies in $Q^+$, and the path has sup diameter at least $a/2+1$. Thus there is an open edge leaving $S$ in $Q^+$. Each edge serves at most $C_d$ blocks.

The failure probability of $R(Q)$ is at most $C e^{-ca}$. The events depend on bonds in the enlarged cubes, so a fixed number of colours makes the events independent within each colour. Among $j$ given blocks, the chance that half or more fail is at most $2^j(Ce^{-ca})^{c_d j}$ by selecting a failing subset in one colour. There are at most $C'n^d C_d^j$ connected sets of $j$ blocks under the stated adjacency in the region of interest, by walking around a spanning tree. Fix $a$ large and then $C_0$ large. Since $|I|\ge |S|/a^d$, either test in~\eqref{iso} forces $|J|$ above a sufficiently large multiple of $\log n$. Summation over $j$ and Borel--Cantelli prove~\eqref{iso}.

We also need a vertex at distance at least $C_0 q$ from each allowed source, accessible in $O(q)$ open steps. On an infinite open path from $o$, take the first vertex $y$ at sup distance $\lceil Bq\rceil$ with $B\ge C_0$. Antal and Pisztora~\cite[Theorem~1.1]{AP} bound the probability that a given pair is connected but its shortest open path exceeds a fixed multiple of its $\ell^1$ distance by $C e^{-c Bq}$ at this separation. Sum over the allowed $o$ and all candidates for $y$ before choosing a path. The resulting bound is summable in $n$ for $B$ large.

The same fact follows from Barlow's event $D_0(Q)$~\cite[Proposition~2.17(a),(c)]{Barlow} for a cube $Q$ centred at the source with side $2\lceil B q\rceil$. This event includes $R(Q)$. An infinite open path from the source connects to the crossing cluster inside $Q^+$, so the source belongs to that cluster. A crossing of $Q$ supplies a vertex at the required distance, and part~(c) bounds their graph distance by $O(q)$. The exceptional probability $C e^{-c Bq}$ is summable after the union bound over sources for large $B$.

\paragraph{Sorting the odometer.}
For $m\le n$ let $f_m=u_m/m$ and use the energy
$\mathcal E(f,g)=\sum_{\{x,y\}}(f(x)-f(y))(g(x)-g(y))$ over unordered open bonds, writing $\mathcal E(f)=\mathcal E(f,f)$. We have
\[
 -\Delta_V f_m=\delta_o-\eta_m/m .
\]
Every nonempty strict superlevel set of $f_m$ at a nonnegative level is connected and contains $o$, since summing this equation over a component gives strictly positive outward flux. The total flux is at most one. Taking the level at the lower end of any bond proves $|f_m(x)-f_m(y)|\le1$ there.

Group levels $t\ge0$ according to $j\le|\{f_m>t\}|<2j$, for dyadic integers $j\ge1$. Each group is an interval up to endpoints. On any subinterval of length $h$ with lower endpoint $t_0$, put $g=\min\{(f_m-t_0)_+,h\}$. Then
\[
 \mathcal E(g)\le\mathcal E(f_m,g)\le h,\qquad
 \int_{t_0}^{t_0+h}|\partial_E\{f_m>t\}|\,dt
 =\sum_{\{x,y\}}|g(x)-g(y)|\le C\sqrt{jh}.
\]
The equality follows bond by bond. At most $4dj$ bonds touch the support of $g$. Thus for $j\ge C_0 N$ the entire interval has length $O(j^{2/d-1})$ by~\eqref{iso}. For $j<C_0 N$ the part below $f_m(y)$, for any $|y-o|\ge C_0q$, has length $O(j/q^2)$. Summing gives $f_m(y)=O(q)$, since $N/q^2\le1$ and there are $O(\log n)$ groups. Apply this to the vertex accessible in $O(q)$ steps. The edge bound gives $\max f_m=f_m(o)=O(q)$.

Integrating the superlevel sizes over the small groups costs at most $C N q$ and also at most $C m q$. The large groups cost $O(\sum_{j\le m+1} j^{2/d})=O(m^{2/d})$ with $j$ dyadic. Consequently
\begin{equation}\label{totalupper}
 L_m\le C m\bigl(m^{2/d}+q\min(m,N)\bigr).
\end{equation}
A second consequence, using the diameter estimate at all levels below $f_m(y)$ together, is
\begin{equation}\label{outside}
 c_0 C_0 q f_m(y)\le C\sqrt{m f_m(y)},\qquad
 u_m(y)\le C m^2/q^2\qquad (|y-o|\ge C_0q).
\end{equation}

\paragraph{Small piles.}
For every $s\ge0$ and $m\le q^2$ we claim
\begin{equation}\label{smallpile}
 \sum_x u_m(x)|x-o|^s\le C_s q^s L_m .
\end{equation}
Set $\delta=1/(4d)$ and $w=(u_m+\delta\eta_m-1/2)_+$. Then $u_m/2\le w\le u_m$. At every toppled site $x\ne o$,
\[
 \Delta_V w(x)\ge (1-\delta\deg x)\eta_m(x)+\delta\sum_{y\sim x}\eta_m(y)\ge\delta .
\]
Indeed if $x$ ends empty, each neighbour retains the grain sent by $x$ at its last toppling. For any $\phi$ vanishing at $o$, summing by parts and discarding $\mathcal E(w\phi)$ yields
\[
 \delta\sum_x w(x)\phi(x)^2\le
 \sum_{\{x,y\}} w(x)w(y)(\phi(x)-\phi(y))^2 .
\]
Take $r(x)=(|x-o|-C_0 q-2)_+$ and $\phi=r^{s/2}$ for $s\ge2$. On bonds where $\phi$ changes, both endpoints satisfy $w\le C q^2$ by~\eqref{outside}. Since $r$ changes by at most one per step,
\[
 \sum_x w(x)r(x)^s\le C_s q^2\sum_x w(x)(1+r(x))^{s-2}.
\]
Starting at $s=2$, interpolation for $0<s<2$ and iteration prove~\eqref{smallpile}.

\paragraph{Intermediate piles.}
We show that for every $m\le n$,
\begin{equation}\label{intermediate}
 D_m\subset B_{C'(q+m^{1/d})\log(2m)}(o).
\end{equation}
Write $u=u_m$, $F(r)=\sum_{|x-o|>r}u(x)^2$. Let $r\ge0$ and $h\ge 6C_0q+12$. A cutoff $\phi$ which vanishes up to $r+1$ and rises linearly to one by $r+h/3$ gives
\[
 \mathcal E(u\phi)\le \sum_{\{x,y\}}u(x)u(y)(\phi(x)-\phi(y))^2
 \le C h^{-2}F(r)
\]
by $\Delta_V u\ge0$ off $o$. By Cauchy--Schwarz, on bonds with both endpoints outside $B_{r+h/3}(o)$ the sum of $|u(x)^2-u(y)^2|$ is at most $C h^{-1}F(r)$.

For $t\ge0$ cut $\{u^2>t\}$ at radius $b'\in[r+h/2,r+2h/3]$, keeping the vertices farther than $b'$ from $o$. Every remaining component reaching beyond $r+h$ has diameter at least $h/3-1$, by following a path in the uncut set back to $o$. Apply~\eqref{iso} to these components. Since each has at most $m+1$ sites, their combined boundary is at least
\[
 c (m+1)^{-1/d}|\{u^2>t,\ |x-o|>r+h\}|.
\]
Integrate in $t$ and average over $b'$. Bonds outside the cut contribute at most the preceding bound on differences of $u^2$. A bond crossing the cut contributes at most the squared value at the outer endpoint after integration, and crosses for a fraction at most $6/h$ of the radii. Thus
\[
 F(r+h)\le C(m+1)^{1/d}h^{-1}F(r).
\]
Choose $h=C''(q+m^{1/d})$ to halve $F$. Since $D_m$ has at most $m+1$ vertices, any vertex there can reach its exterior in at most $m+1$ steps. The edge bound gives $u\le m(m+1)$ and $F(0)\le C m^5$. After $O(\log(2m))$ steps the remaining squared sum is less than one. Integrality proves~\eqref{intermediate}.

\paragraph{The borderline sum.}
At $s=d-2$ the weight at addition $m$ contains exactly $m^{-2}$ after the spatial factor $|X-o|^s$ is extracted. We need the bound
\begin{equation}\label{energy}
 \sum_{m\le 2n,\ m\ {\rm dyadic}}\frac{L_m}{m^2}\le Cq .
\end{equation}
Bounding $L_m$ separately in~\eqref{totalupper} would cost an extra factor $\log q$ between $q$ and $N$. Instead, for each toppled site, choose that site or a neighbour retaining a grain. Each chosen site can be used at most $2d+1$ times. The edge bound on $f_m$ gives
\[
 L_m/m\le (2d+1)\sum_x\eta_m(x)f_m(x)+m+1 .
\]
For a fixed power of two $B\ge 4d(2d+1)$, we therefore have
\begin{align*}
 \mathcal E(f_{Bm})-\mathcal E(f_m)
 &\ge 2\mathcal E(f_{Bm}-f_m,f_m)\\
 &=2\sum_x\left(\frac{\eta_m(x)}m-\frac{\eta_{Bm}(x)}{Bm}\right)f_m(x)
 \ \ge\ c'\frac{L_m}{m^2}-C',
\end{align*}
since all heights are at most $2d$. Sum over dyadic $m$. All but $\log_2 B$ of the positive energy terms cancel or are paired with a negative term of the same size. Each remaining energy is at most $f_{Bm}(o)=O(q)$ by the preceding estimates applied with $2Bn$ in place of $n$. This proves~\eqref{energy}.

\paragraph{Summing the contributions.}
Use blocks $m/2<M\le m$ with $m$ dyadic up to the first power of two at least $n$, truncating the last block at $n$. We may apply the preceding bounds at $2n$, changing only constants. Write $a_s=(2+s)/d$. By uniform control of $n^\alpha/L_n$, a block contributes to $A_n(o,s)$ at most
\[
 C_s m^{-1-a_s}\sum_x u_m(x)|x-o|^s.
\]
For $m\le q$ we have $L_m\le C m^3$ and radius at most $m$. The resulting geometric sum is $O_s(q^{2+s-a_s})$, the order given by the tip.

For $q<m\le q^2$,~\eqref{smallpile} and~\eqref{totalupper} bound each block by
\[
 C_s\left(q^s m^{-s/d}+q^{s+1}\min(m,N)m^{-a_s}\right).
\]
The first term sums to $O_s(q^{s(1-1/d)}\log q)$, smaller than the tip bound. If $a_s\ne1$, the second term sums geometrically on either side of $N$. For $a_s>1$ its largest order is $q^{s+2-a_s}$ at $q$, and for $a_s<1$ it is $q^{s+1} N^{1-a_s}=q^{\beta_s}$ at $N$. For $a_s=1$ use~\eqref{smallpile} and~\eqref{energy} directly to obtain $O(q^{s+1})$. When $d=2$, $s=0$,~\eqref{energy} alone gives the bound for all blocks.

In the remaining cases, for $q^2<m<H_n^d$,~\eqref{intermediate} and~\eqref{totalupper} give at most
\[
 C_s(\log q)^s (1+q/m^{1/d})^s(1+qN/m^{2/d})
\]
per block. There are $O(\log q)$ such blocks. The power of $q$ at $m=q^2$ is
$s(1-2/d)+1+d/(d-1)-4/d$. For $d>2$ this is below the chamber exponent by $(2-d/(d-1))a_s>0$. For $d=2$ it is one, below the tip exponent since $s>0$. The logarithmic factors are absorbed in both cases. Finally each block with $m\ge H_n^d$ costs $O_s(1)$ by~\eqref{disp}, applied at $2n$ with $H_{2n}\asymp H_n$. These blocks sum to $O_s(q)$. This proves the upper bound in~\eqref{lower}.\hfill$\square$

\section{A Finite Check in Two Dimensions}

At $n=14\,400$ grains, the fraction of topplings in the second half is $(L_n-L_{7200})/L_n$. The corollary predicts a limiting value of $75\%$. We computed $L_{7200}$ with \texttt{halfway.py}, which also reproduces all six totals recorded at $7\,056$, $7\,396$ and $14\,400$ grains.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & First half & Additions $7\,201$--$14\,400$ & All topplings & Second-half share\\
\midrule
$0.99$ & $998\,714$ & $2\,970\,327$ & $3\,969\,041$ & $74.84\%$\\
$0.70$ & $3\,861\,310$ & $11\,230\,034$ & $15\,091\,344$ & $74.41\%$\\
\bottomrule
\end{tabular}
\end{center}
The observed proportions differ from the limit by $0.16$ percentage points at $p=0.99$ and $0.59$ at $p=0.70$. Each row of \texttt{halfway.csv} describes one environment in $[-80,80]^2$. Both use the same edge marks, conditioned on an open path from the centre to the rim at $p=0.70$. No grains reached the rim.

We can also compare the distances of the topplings in the two halves. For a half $I$ of the additions let
\[
 A(I)=
 \frac{\displaystyle\sum_{m\in I}\sum_x \bigl(u_m(x)-u_{m-1}(x)\bigr)|x-o|^2/m}
      {\displaystyle\sum_{m\in I}\sum_x \bigl(u_m(x)-u_{m-1}(x)\bigr)} .
\]
In two dimensions the quantity being averaged is $b^2 Z_n^2$. The limiting independence and the moment bound imply $A(I)\to b^2/4$ in either half. Taking their ratio eliminates $b$. We repeated the two simulations one addition at a time, keeping a queue of unstable sites. The counts agreed with the table. At $p=0.99$ the two averages were $0.037628$ and $0.037456$, giving a second-to-first ratio of $0.99542$. At $p=0.70$ they were $0.055461$ and $0.054742$, giving $0.98703$. Both ratios are close to the predicted value of one.

The discrepancy is larger at the critical weight $T_n^{-2}$. The first $\sqrt n=120$ additions account for $59.85\%$ of the total weight at $p=0.99$ and $51.69\%$ at $p=0.70$. Equation~\eqref{shift} predicts $50\%$ in the limit. The corresponding values of $\E_o[T_n^{-2}]/(2\log n)$ are $1.2744$ and $1.1166$, compared with a limit of one. These two coupled environments give a finite check of the formulas. They cannot establish independence or measure the rate of convergence.

\paragraph{Lean verification.}
The formal proof of~\eqref{limit} starts from the percolation model
and ball theorem of Bou-Rabee~\cite{BR}. Each addition has its own list
of legal firings. The module \texttt{Additions} proves that concatenating
the lists gives a stabilization and constructs a record at each fixed
source. In \texttt{JointLimit}, the same $\rho$ and $\kappa$ occur in
the grain limit, the total count and the joint law. The count limit holds
for arbitrary sequences of allowed sources. For each bounded
continuous test and each tolerance, one threshold works for all the
allowed sources and all completed records. The test divides the position
at addition $m$ by $bm^{1/d}$. In the plane, \texttt{PlanarRecord}
gives the joint limit $(\sqrt{U_0},U_1U_2)$ for time and squared relative
radius, and the fraction $3/4$ after the halfway point.

For the weighted laws, \texttt{MovingMoment} proves the finite limit
for $\gamma<\alpha$ and \texttt{DivergentMoment} proves divergence for
$\gamma\ge\alpha$, both uniformly over the allowed sources.
The first proof uses~\eqref{duhamel} to obtain~\eqref{disp}, then
summation by parts to control the earliest additions.
At a fixed source, \texttt{FixedCritical} gives the coefficient of
$\log n$ and \texttt{FixedCutoff} proves~\eqref{shift} for continuous
$f$, uniformly in $v$ and on compact intervals of $\lambda$.
The proof uses a single ball containing the relative positions in the
entire record. Its radius may depend on the source.

The module \texttt{CommonLimit} puts the general joint and weighted laws on one event.
For bounded shifts, \texttt{HeatMinimum} gives the order $\log n$ of
the minimum. In the proof of the upper bound in~\eqref{lower},
\texttt{IsoTransfer} gives~\eqref{iso} and \texttt{IsoShort} obtains
the short paths directly from crossings of good cubes.
\texttt{SwitchSources} constructs the straight paths in~\eqref{length}
and \texttt{PlanarGap} proves~\eqref{two}. The separation after normalization
is in \texttt{PlanarTime}. The chamber proof uses
\texttt{LowRoute} for the first visit to a face and
\texttt{RandomChamberApplication} for the choice of translations.
\texttt{BallChamberMaximum} gives the two bounds in~\eqref{lower}.
The second proof from the grain measure alone remains a paper argument.

\paragraph{Acknowledgements.}
AI systems were used to derive the arguments, write the simulation checks and prepare the manuscript.

\end{document}